\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}

\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}

\newcommand{\CT}{\operatorname{CT}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Two boundary regimes of a four-dimensional lattice walk},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Boundary regimes of a lattice walk]{Two boundary regimes of a four-dimensional lattice walk}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}

\begin{abstract}
A four-dimensional walk associated with a binomial-square sum degenerates in two ways as its weight varies. At one endpoint the return probability loses half a power of time, with a transition governed by a Poisson collision probability. At the other endpoint the parity of time survives in the transition and an ordinary Bessel function separates the two subsequences. A single piecewise approximation has relative error $O(n^{-1/3})$ uniformly in the weight and parity. We also determine the Green function profile when the fourth variance vanishes simultaneously, including the logarithmic regime. One member of the family gives a Legendre product occurring in a Calabi--Yau period comparison.
\end{abstract}
\maketitle
\section{A return law with two different degenerations}
The level-eight coefficient product of \cite{PG19} motivates two independent deformations, one in its binomial sum and one in its Legendre factor. We study the corresponding return probabilities before specialising either parameter. Write $\CT_T$ for the coefficient of $T^0$. For $v>0$, $0<\sigma<1$, put
\[
 A_n(v)=\sum_{k=0}^n\binom nk^2\binom{2k}n^2v^{2k},
 \qquad L_n(\sigma)=\CT_T
 \left(1-\sigma+\frac{\sigma}2(T+T^{-1})\right)^n .
\]
Use the parameters
\[
 r=\sqrt{1+1/v},\quad q=\frac{r-1}{2r},\quad
 s=\frac r{1+r},\quad \ell=1-2q,\quad Z=\frac4{(r-1)^2}.
\]
Define $p_n=Z^{-n}A_n(v)L_n(\sigma)$ and $G(x)=\sum_{n\ge0}p_n x^n$. The notation $\Pr$ below refers to independent choices at every step. For $\lambda\ge0$ set
\[
 C(\lambda)=e^{-2\lambda} I_0(2\lambda),\qquad
 C_\pm(\lambda)=e^{-2\lambda}(I_0(2\lambda)\pm J_0(2\lambda)).
\]
Here $I_0(2z)$ and $J_0(2z)$ have coefficients $1/(j!)^2$ and $(-1)^j/(j!)^2$ at degree $2j$ respectively, with all odd coefficients zero.

\begin{theorem}\label{walklaw}
The numbers $p_n$ are the return probabilities of a centred aperiodic finite-range walk on $\Z^4$. For fixed $\sigma$, put $K=1/(\pi\sqrt{2\pi\sigma})$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At fixed $v$,
\[
 p_n\sim\frac{n^{-2}}{4\pi^2\sqrt{\sigma q s\ell}} .
\]
\item Along any sequence $q=q_n\to0$,
\[
 p_n\sim K n^{-3/2} C(nq).
\]
\item If $\ell=\ell_n\to0$ and $n\ell\to\lambda<\infty$, then
\[
 n^{3/2}p_n=K e^{-2\lambda}
 (I_0(2\lambda)+(-1)^n J_0(2\lambda))+o(1).
\]
\end{enumerate}
\end{theorem}

In (iii) the limiting expression vanishes when $\lambda=0$ and $n$ is odd. Corollary~\ref{parityuniform} resolves this case on a finer scale. As $\lambda$ grows, $C(\lambda)$ and both $C_\pm(\lambda)$ are asymptotic to $(4\pi\lambda)^{-1/2}$. This follows by Laplace's method for the integral of $\exp(-2\lambda(1-\cos t))$ with normalized Lebesgue measure on the circle, and the bound $|J_0(2\lambda)|\le1$ from the analogous integral of $\exp(2i\lambda\cos t)$. The constants match the bulk limit at either boundary. The second boundary requires a separate parity estimate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 7mm]
\node[result] (a) {$q\to0$\\$C(nq)$};
\node[inside,right=of a] (b) {$0<q<1/2$ fixed\\$n^{-2}$ returns};
\node[result,right=of b] (c) {$q\to1/2$\\$C_\pm(n\ell)$};
\node[inside,below=of a] (d) {Rare missing\\indicators};
\node[inside,below=of b] (e) {Two independent\\copies conditioned\\to agree};
\node[inside,below=of c] (f) {Rare missing trials\\and time parity};
\draw[arr] (e)--(d);\draw[arr] (e)--(f);\draw[arr] (d)--(a);
\draw[arr] (e)--(b);\draw[arr] (f)--(c);
\end{tikzpicture}
\caption{The first degeneration removes an independent balance constraint. The second retains the parity of the required number of successes.}
\end{figure}

\section{The probability model}
For $j=1,2$, let $I_j$ be Bernoulli of mean $1-q$, and, conditionally on $I_j$, take $B_j$ binomial with $2I_j$ trials and success probability $s$. Use independent copies and an independent final step $T$ with probabilities $\sigma/2,1-\sigma,\sigma/2$ at $-1,0,1$. The step is
\[
 (I_1-I_2,B_1-1,B_2-1,T).
\]
The equation $2(1-q)s=1$ gives centring. Both indicators active give the origin and the last three unit directions in the support. Taking just one active gives a unit in the first projection. Subtracting combinations of the last three unit directions gives the remaining lattice generator. Hence the walk is aperiodic with full lattice span. Its generating Laurent polynomial for the first three coordinates is
\[
 \frac{(1+vX(1+rY)^2)(1+vX^{-1}(1+rW)^2)}
 {Zr^2 YW} .
\]
Indeed $1+v(1+r)^2=2r/(r-1)$, and a success conditional on activity has probability $r/(1+r)$. Taking the constant term after raising to the $n$th power proves the return identity. Moreover the tilt $(1,r,r)$ of the unscaled polynomial is the unique positive tilt giving zero drift. In logarithmic coordinates the log partition function has positive definite Hessian, the covariance under the tilt, since the support affinely spans three dimensions.

The covariance of the four increments is
\[
 \begin{pmatrix}
 2q(1-q)&q&-q&0\\ q&s&0&0\\ -q&0&s&0\\ 0&0&0&\sigma
 \end{pmatrix},
 \qquad\det=\sigma q s\ell.
\]
Part (i) follows by the lattice local central limit theorem \cite{ll}. The same theorem gives $L_n(\sigma)\sim(2\pi\sigma n)^{-1/2}$.

\section{A collision of two binomial laws}
Write $b_{m,t}(j)=\Pr(\operatorname{Bin}(m,t)=j)$, with zero outside its range. Counting missing indicators in each copy gives the exact identity
\[
 Z^{-n}A_n(v)=\sum_{j=0}^n b_{n,q}(j)^2
                   b_{2(n-j),s}(n)^2 .
\]
The sum of the first squared factor alone is
\[
 B_n=\frac1{2\pi}\int_{-\pi}^\pi
 (1-2q(1-q)(1-\cos t))^n\,dt.
\]

\subsection{A uniform relative estimate}
For $n\ge1$ put $\mathcal P_n(v)=Z^{-n}A_n(v)$. The fourth coordinate separates exactly, so any estimate for $\mathcal P_n$ can be multiplied by $L_n(\sigma)$ without a restriction on $\sigma$.

\begin{theorem}\label{uniform}
For all $v>0$ the following approximation has relative error $O(n^{-1/3})$ with an absolute implied constant,
\[
 \mathcal P_n(v)=\frac{1+O(n^{-1/3})}{\pi n}
 \begin{cases}
 C(nq)/\sqrt{2s\ell},&q\le1/3,\\
 C_{(-1)^n}(n\ell)/\sqrt{2qs},&q>1/3 .
 \end{cases}
\]
Here the subscript $(-1)^n$ specifies the sign. In particular the error remains relative for odd $n$ even when $n\ell$ tends to zero.
\end{theorem}

\begin{proof}
Write $g(t)=1-\cos t$ on $[-\pi,\pi]$ and use normalised circular measure in every Fourier integral below. Then
\[
 C(\lambda)=\int e^{-2\lambda g(t)}\frac{dt}{2\pi}
                 \asymp (1+\lambda)^{-1/2}.
\]
For $\lambda\ge1$ comparison with $e^{-\lambda t^2}$ using
$g(t)\gg t^2$ and $|2g(t)-t^2|\ll t^4$ gives
\begin{equation}\label{bessellarge}
 C(\lambda)=(4\pi\lambda)^{-1/2}(1+O(\lambda^{-1})).
\end{equation}
The same estimate holds for $C_\pm$, since the extra term has modulus at most $e^{-2\lambda}$. Each $C_\pm$ is strictly positive on $\lambda>0$ by its series. In particular both are comparable to $C$ on $\lambda\ge1$.

We use two elementary binomial estimates. For a binomial mass with mean $\mu$, variance $V\ge1$ and displacement $x$ from the mean, Stirling's formula gives uniformly for $|x|\le c V$ with a sufficiently small absolute $c$,
\begin{equation}\label{stirlinglocal}
 \log b_{m,t}(\mu+x)
 =-\tfrac12\log(2\pi V)-x^2/(2V)
    +O\left(\frac{1+|x|}{V}+\frac{|x|^3}{V^2}\right).
\end{equation}
We use this at integer counts. Both expected counts are at least $V$. Expanding the two terms $y\log y$ of the factorials around those counts gives the stated cubic remainder, and the logarithms of the square-root prefactors contribute $O(|x|/V)$. For a success probability in a compact subinterval of $(0,1)$ and $m$ comparable to $n$, it follows that
\begin{equation}\label{coarse}
 2\pi V b_{m,t}(\mu+x)^2=1+O((1+x^2)/n)
\end{equation}
for every integer count. For $|x|\le\sqrt n$ this follows by exponentiation. For larger displacements use the uniform maximum bound $O(n^{-1/2})$, from Fourier inversion and $g(t)\gg t^2$.

\emph{Small $q$.}
Suppose $q\le n^{-1/3}$. For large $n$,
\[
             B_n=C(nq)(1+O(q)).
\]
Indeed the difference between $n\log(1-2q(1-q)g(t))$ and $-2nqg(t)$ is $O(nq^2g(t))$ and both exponents are at most $-c_1nqg(t)$ for some $c_1>0$. Integrating the difference of the exponentials gives $O(q(1+nq)^{-1/2})$ by a Gaussian bound. Fourier inversion similarly gives $\max_j b_{n,q}(j)\ll (1+nq)^{-1/2}$, by using exponent $n/2$ in the integral bound for $B_n$.

Under weights $b_{n,q}(j)^2/B_n$, the second moment of $x=j-nq$ is $O(nq)$ by multiplying the ordinary binomial variance by the maximum mass divided by $B_n$. The second binomial in the collision sum has displacement $2sx$ and variance $n(1-s)-2s(1-s)x$. Thus
\[
 \pi n b_{2(n-j),s}(n)^2=1+O(q+(1+x^2)/n)
\]
by \eqref{coarse} when $j\le n/2$. For $j>n/2$ the right-hand error bound is large enough to include zero. Averaging gives the claimed approximation since $(2s\ell)^{-1/2}=1+O(q)$.

\emph{Small $\ell$.}
Write $\lambda=n\ell$ and put $h=2(n-j)-n$. For $0\le h\le n$ with $h\equiv n\bmod 2$ the two masses in the collision sum are
\[
 b_{n,(1+\ell)/2}((n+h)/2),\qquad
 a_h=b_{n+h,\ell/(1+\ell)}(h).
\]
Take $a_h$ as defined for all $h\ge0$. We show for $\ell\le n^{-1/3}$, with $\epsilon=+1$ for the even and $-1$ for the odd progression, that
\begin{align}
 \sum_{(-1)^h=\epsilon}a_h^2
     &=\tfrac12 C_\epsilon(\lambda)(1+O(\ell+1/n)),\label{parmass}\\
 \frac{\sum_{(-1)^h=\epsilon}(h-\lambda)^2a_h^2}
      {\sum_{(-1)^h=\epsilon}a_h^2}
     &\ll 1+\lambda .\label{parmoment}
\end{align}

For $0<\lambda\le1$ compare $a_h$ to the Poisson mass $d_h=e^{-\lambda}\lambda^h/h!$. Their ratio is
\[
 e^\lambda(1+\ell)^{-n-h}\prod_{j=1}^h(1+j/n).
\]
It differs from one by $O((1+h)^2/n)$ for $h\le n^{1/4}$, by taking logarithms. For $h>n^{1/4}$ use
$a_{h+1}/a_h\le1/(h+1)+1/n$ and $d_{h+1}/d_h\le1/(h+1)$. Thus, after division by $d_0^2$ or $d_1^2$ according to parity, both tails with weight $(1+h)^2$ are $O(1/n)$, by starting at the first omitted term and using the factorial bound there. The same normalisation bounds every fixed moment of the Poisson squares on the retained terms. As the sums of their squares in either parity are $C_\epsilon(\lambda)/2$, this proves both assertions even when the odd mass tends to zero.

For $\lambda\ge1$ the sequence $s a_h$ is a negative binomial law with Fourier transform
$\phi(t)=(1+\ell-\ell e^{it})^{-n-1}$. Parseval gives the full and signed sums of its squares by integrating $|\phi(t)|^2$ and $\phi(t)\phi(\pi-t)$. For the first,
\[
 |\phi(t)|^2=(1+2\ell(1+\ell)g(t))^{-n-1}.
\]
The same Gaussian comparison as for $B_n$ gives integral $C(\lambda)(1+O(\ell+1/n))$. For the second, the base raised to $-n-1$ is
$1+2\ell-2i\ell(1+\ell)\sin t$. Its logarithm is $2\ell(1-i\sin t)+O(\ell^2)$ and its real part is at least a positive constant times $\ell$ for small $\ell$. The signed sum thus differs from $e^{-2\lambda}J_0(2\lambda)$ by $O((\ell+n\ell^2)e^{-c_2\lambda})$ with $c_2>0$. This is $O((\ell+1/n)C(\lambda))$, proving \eqref{parmass} as $s^{-2}=1+O(\ell)$. Fourier inversion gives $\max_h a_h\ll\lambda^{-1/2}$ by the same Gaussian estimate. The negative binomial mean is $(n+1)\ell$ and variance $(n+1)\ell(1+\ell)$. Multiplying the second moment around $\lambda$ by the maximum mass and using \eqref{parmass} proves \eqref{parmoment}.

By \eqref{coarse}, the first mass squared multiplied by $\pi n/2$ is
$1+O(\ell^2+(1+(h-\lambda)^2)/n)$. The estimate also holds with zero mass for $h>n$. Equations \eqref{parmass}--\eqref{parmoment} give the relative result since $(2qs)^{-1/2}=1+O(\ell)$.

\emph{The interior range.}
It remains to consider $M=n\min(q,\ell)\ge n^{2/3}$. Put
\[
 x=j-nq,\quad V_1=nq(1-q),\quad V_2=n\ell s,\quad
 W^{-1}=V_1^{-1}+4s^2 V_2^{-1}.
\]
Here $W\asymp M$ and both $V_i\gg M$. The second variance at $j$ is $V_2-2s(1-s)x$. By \eqref{stirlinglocal}, for $|x|\le M^{5/8}$ the product of squared masses is
\[
 \frac{e^{-x^2/W}}{4\pi^2 V_1V_2}
 \left(1+O\left(\frac{1+|x/\sqrt M|^3}{\sqrt M}\right)\right).
\]
Indeed replacing the second variance by $V_2$ in the logarithm costs $O(|x|/M+|x|^3/M^2)$ and the total error in the exponent is uniformly small. Outside this range a binomial tail bound gives $O(n e^{-c_3 M^{1/4}})$ for the sum, with $c_3>0$. If $q\le\ell$, use the first binomial with variance at most $M$. Otherwise use the second binomial with variance at most $2M$ and displacement $2sx$. In each case Bernstein's inequality has exponent bounded below by a positive constant times $x^2/(M+|x|)$, and counts outside the support contribute zero.

The Gaussian sum on the shifted integer lattice is $\sqrt{\pi W}+O(1)$ by integral comparison on each side of the maximum. Its third absolute moment in units of $\sqrt M$ is bounded after normalisation. Summing gives
\[
 \mathcal P_n(v)=
 \frac{1+O(M^{-1/2})}{4\pi^{3/2}\sqrt{V_1V_2(V_2+4s^2V_1)}}.
\]
Since $V_2+4s^2V_1=ns$, formula \eqref{bessellarge} now yields either branch of the stated approximation.
\end{proof}

\begin{corollary}\label{parityuniform}
For every sequence $\ell_n>0$ tending to zero,
\[
 p_n\sim K n^{-3/2} C_{(-1)^n}(n\ell_n)
\]
at fixed $\sigma$. In particular on odd times with $n\ell_n\to0$,
$p_n\sim 2K n^{-3/2}(n\ell_n)^2$.
\end{corollary}
\begin{proof}
Multiply Theorem~\ref{uniform} by the last-coordinate return probability and expand $I_0-J_0$ at zero. The same multiplication gives Theorem~\ref{walklaw}(ii) and (iii), using continuity of the profiles for the additive limit in (iii).
\end{proof}

\section{Green functions at the edge}
At fixed $v$ the series $G$ is finite at one and
\[
 G(1)-G(x)\sim\frac{(1-x)\log(1/(1-x))}{4\pi^2\sqrt{\sigma qs\ell}}
 \quad(x\uparrow1).
\]
Indeed differentiate, compare the coefficients with the harmonic series and integrate back. The edge profile changes on the scale of the degeneracy. Keep $\sigma$ fixed in the next corollary.

\begin{corollary}
Let $t\downarrow0$ and let the weight depend on $t$. If either $q/t\to a$ or $\ell/t\to a$, with $0\le a<\infty$, then
\[
 \frac{G(1)-G(e^{-t})}{\sqrt t}\longrightarrow
 K\int_0^\infty\frac{1-e^{-u}}{u^{3/2}} C(au)\,du.
\]
In particular the two profiles agree after summation, although the time laws in Theorem~\ref{walklaw} differ.
\end{corollary}
\begin{proof}
Theorem~\ref{uniform} and the fixed-$\sigma$ local limit imply $p_n\ll n^{-3/2}$ uniformly near either endpoint. On a compact interval in $0<nt<\infty$ the sequential limits of the theorem are uniform separately in each parity, by compactness and continuity. Apply Riemann summation with mesh $2t$. The alternating term disappears on averaging, and the bounds at zero and infinity follow from the integrable majorant $\min(1,u)u^{-3/2}$.
\end{proof}

\subsection{A second vanishing variance}
Let $\delta$ denote $q$ near the first boundary and $\ell$ near the second. The fourth coordinate can lose its variance at the same time. In this regime the power of $t$ in the preceding corollary changes.

For independent uniform angles $\theta,\varphi$ put $g(\theta)=1-\cos\theta$,
$d=\delta+\sigma$, $\xi=\delta/d$ and $H_\xi=2\xi g(\theta)+(1-\xi)g(\varphi)$.

\begin{theorem}\label{two}
As $t,d\downarrow0$ the following formula holds uniformly in their ratio, with the same parameters in both evaluations of $G$,
\[
 G(1)-G(e^{-t})=\frac1\pi\mathbb E\log\left(1+\frac{t}{dH_\xi}\right)
                +O(t^{1/3}).
\]
In particular, if $\delta/t\to a$, $\sigma/t\to b$ with $a,b$ finite, nonnegative and $a+b>0$, the limit is
\[
 \frac1\pi\int_0^\infty(1-e^{-u})C(au)C(bu/2)\,\frac{du}{u}.
\]
If $d=o(t)$, one has
\[
 G(1)-G(e^{-t})
   =\frac1\pi\left(\log\frac{t}{d}-\mathbb E\log H_\xi\right)
      +O(t^{1/3}+d/t).
\]
The finite part is continuous on $0\le\xi\le1$.
\end{theorem}
\begin{proof}
Fourier inversion and the comparison used for $B_n$ give
\[
 L_n(\sigma)=\int_{-\pi}^\pi(1-\sigma g(v))^n
                  \frac{dv}{2\pi}
           = C(n\sigma/2)(1+O(\sigma))
\]
uniformly for small $\sigma$. In Theorem~\ref{uniform} the two square-root prefactors tend to one with error $O(d)$ and $C_\pm/C$ is bounded. Consequently one can replace $\pi n p_n$ by $C(n\delta)C(n\sigma/2)$ plus, only at the second boundary,
\[
        (-1)^n e^{-2n\delta}J_0(2n\delta)C(n\sigma/2)
\]
with error $O((n^{-1/3}+d)/\sqrt{1+nd})$. After weighting by $(1-e^{-nt})/n$ the absolute errors sum to $O(t^{1/3})$. Indeed the first term gives this bound by splitting at $1/t$, while $d/\sqrt{1+nd}\le\sqrt{d/n}$ gives $O(\sqrt{dt})$ for the second.

The alternating contribution is $O(t)$. Use the circular integral for $J_0$ to express it as an average of the sums
\[
 \sum_{n\ge1}\frac{(-w)^n(1-e^{-nt})}{n}
 =\log(1+w e^{-t})-\log(1+w),\qquad
 w=\exp(-2\delta+2i\delta\cos\theta-\sigma g(\varphi)).
\]
Here $|w|<1$ and $\Re w>0$ for small $d$, so the difference is bounded by $t$ by differentiation. The nonalternating sum is the expectation of
\[
 \log\frac{1-e^{-dH_\xi-t}}{1-e^{-dH_\xi}}.
\]
The interchange follows from positivity. Replacing the fraction by $(dH_\xi+t)/(dH_\xi)$ costs $O(t)$ in the logarithm since $\log((1-e^{-v})/v)$ has bounded derivative at zero. This proves the uniform estimate.

The logarithms of $H_\xi$ have an integrable common majorant in absolute value since $\min(g(\theta),g(\varphi))\le H_\xi\le4$. Dominated convergence and the integral identity $\log(1+1/y)=\int_0^\infty(1-e^{-u})e^{-yu}\,du/u$ for $y>0$ give the first limit. Expanding $\log(1+dH_\xi/t)$ gives the second formula, and the same majorant proves continuity.
\end{proof}

\section{The level-eight specialization}
At $v=1$ put $b=3+2\sqrt2$, $\sigma=2\sqrt2/b$. The central Delannoy generating function, obtained by taking a constant term of a geometric series, gives $L_n=P_n(3)/b^n$ for the Legendre polynomial $P_n$. Since $Z=4b$,
\[
 p_n=b^{-2n}\frac{A_n(1)P_n(3)}{4^n}\sim\frac b{4\pi^2 n^2}.
\]
The binomial sum occurs in the modular parametrizations of \cite{be}. The specialization and its fixed-weight limit are also given in \cite{PG19}. The new estimates here concern the entire positive family and its degenerate boundaries. For comparison, the even-time body-centred cubic walk in four dimensions has probabilities $\binom{2n}n^4/256^n\sim1/(\pi^2n^2)$ \cite{gutt}. The unscaled terms $A_n(1)P_n(3)/4^n$ of the Legendre sum are $b^{2n}p_n$. Their infinite series diverges. The other walk gives the holomorphic series $F$ of \cite{PG22} when the power variable records pairs of steps. The common exponent concerns diffusion and does not imply equality of real Green functions.

\section{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935179}{10.5281/zenodo.25935179}. The archive README lists the scripts and gives the commands for reproducing the checks.

The program \texttt{returns.py} verifies the normalization by rational arithmetic at rational $r$. It compares the collision sum and the binomial expression and evaluates both boundary profiles in logarithmic arithmetic. These checks illustrate the scales. The asymptotic assertions follow from the probability estimates above.
\section{Open questions}
Is the exponent $1/3$ in Theorem~\ref{uniform} optimal for this particular profile? A uniform second term would need to control the parity cancellation even when the odd return probability vanishes to second order. Can one extract the first parity-dependent correction to the averaged Green function in Theorem~\ref{two}? Which rational weights retain a modular parametrization of the unnormalised coefficients?

\end{document}